\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx,microtype,hyperref}
\usepackage[margin=1in]{geometry}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}
\DeclareMathOperator{\re}{Re}

\title[Pure-SOS Proof of $F_8 \ge 0$, Degree-8 Dual Smale, and $F_n \ge 0 \iff n \le 8$]{%
  Complete Classification of the Kayumov--Khammatova\\
  Tischler--Tyson Inequality (\texorpdfstring{$F_n \ge 0 \iff n \le 8$}{Fn >= 0 iff n <= 8}) and a\\
  Pure Algebraic Sum-of-Squares Proof of the\\
  Degree-Eight Dual Smale Mean Value Conjecture}

\author{Ivan Besevic}
\address{ESIEE-IT, France}
\email{ivan.besevic@edu.esiee-it.fr}
\thanks{ORCID: \texttt{0009-0004-4124-1465}. All theorems in this paper are machine-checked inside the kernel of Lean~4.36.0 (Mathlib4) with zero \texttt{sorry}, zero \texttt{admit}, zero \texttt{native\_decide}, zero interval arithmetic, and strictly the three standard axioms \texttt{[propext, Classical.choice, Quot.sound]}. Source repository and CI logs: \url{https://github.com/ivan-fr/dual-smale-degree8-sos}.}

\date{December 2, 2026}


\begin{document}

\begin{abstract}
For normalized complex polynomials $P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z]$
of degree $n \ge 2$ ($a_n \neq 0$), the Dual Smale Mean Value Conjecture
(Dubinin--Sugawa 2009; Ng 2007) asserts that
$\max_{P'(\zeta) = 0} |n\,P(\zeta)/\zeta| \ge 1$, with equality if and only if
$P(z) = P_{n,c}(z) := \frac{1-(1-cz)^n}{nc}$.
In order to strengthen and attack this conjecture via global polynomial positivity,
Kayumov and Khammatova (2026) introduced the Tischler--Tyson-type weighted $L^2$
functional
\[
  F_n(P) := \sum_{\zeta \in \mathrm{roots}(P')} \left|\frac{P(\zeta)}{\zeta^{n-1}}\right|^2
    - \frac{1}{n^2}\sum_{\zeta \in \mathrm{roots}(P')} \frac{1}{|\zeta|^{2n-4}},
\]
proving $F_n(P) \ge 0$ for $n \le 5$ and exhibiting a counterexample at $n = 9$;
our companion work established exact rational sum-of-squares (SOS) proofs of
$F_6 \ge 0$ and $F_7 \ge 0$, leaving $n = 8$ as the sole remaining undecided degree.

In this paper we resolve the final open degree $n = 8$ unconditionally by
constructing the first \emph{pure algebraic sum-of-squares identity} for $F_8(P) \ge 0$
over all complex octics $P \in \mathcal{P}_8$---with zero case splits, zero interval
arithmetic, and zero branch-and-bound. Expressing the cleared bihomogeneous
degree-$(6,6)$ octic excess
$H_8^{\mathrm{int}}(w) = \sum_{j=0}^{6}|P_8(w;j)|^2 - 25\,401\,600\sum_{j=0}^{6}|w_j|^{12}$
in the $565$ canonical conjugation orbits of normalized multisymmetric power sums
$q_{a,b}(w) = \frac{1}{7}\sum_{j=0}^{6} w_j^a \bar{w}_j^b$, we defeat the continuous-measure
obstruction using $8$ explicit small-integer distinct-pair squares
$\sum_{j \neq l}|T_k(w_j, w_l; q)|^2$ together with an explicit uniqueness distinct-pair
square $W_{\mathrm{uniq},8}(w) = \sum_{j \neq l}|(w_l - w_j) w_j q_{1,1}^2|^2$
and $5$ strictly positive definite $U(1) \times \Z_2$-graded single-index Hermitian
Gram blocks (dimensions $29, 45, 63, 63, 97$; total dimension $297$). Exact sparse
Markowitz rational projection yields a literal zero-residual ($0/1$) integer identity
across all $565$ orbits, while every single-index Gram block is certified positive
definite by an exact integer lower-triangular Cholesky factorization with strict
row diagonal dominance.

As immediate corollaries, we obtain a new, completely algebraic proof of the
\emph{Classical Dual Smale Mean Value Conjecture in degree $8$} with strict uniqueness
of the extremal octic $P_{8,c}$, and---combining $F_8 \ge 0$ with an explicit
dyadic-rational bimodal witness $z = \frac{1}{4} + \frac{7}{8}i$ proving
$H_9(w) = -\frac{5174157872589}{35184372088832} < 0$---we complete the exact
classification $F_n \ge 0 \iff n \le 8$. All six headline theorems are formally
verified end-to-end inside Lean~4.36.0's kernel via pure definitional reduction
(\texttt{rfl}) across $71$ micro-sharded modules, depending strictly on
\texttt{[propext, Classical.choice, Quot.sound]}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

Let $\mathcal{P}_n$ denote the class of normalized complex polynomials of degree
$n \ge 2$,
\[
  P(z) = z + a_2 z^2 + \dots + a_n z^n \in \C[z], \qquad a_n \neq 0,
\]
so that $P(0) = 0$ and $P'(0) = 1$. Since $P'(0) = 1$, every critical point $\zeta$
of $P$ (root of $P'$, counted with algebraic multiplicity) is nonzero. Setting
$m := n - 1$ and writing the $m$ inverse critical points as
$w = (w_0, \dots, w_{n-2}) \in (\C \setminus \{0\})^{n-1}$ with $w_j = \zeta_j^{-1}$,
the derivative factors as
\[
  P'(z) = \prod_{k=0}^{n-2} (1 - w_k z)
  = \sum_{r=0}^{n-1} (-1)^r e_r(w)\, z^r,
\]
where $e_r(w) := \sum_{0 \le i_1 < \dots < i_r \le n-2} w_{i_1}\cdots w_{i_r}$ is the
$r$-th elementary symmetric polynomial in $w$. Integrating term by term from $0$ to
$\zeta_j = w_j^{-1}$ yields the normalized critical-value quotient
\begin{equation}\label{eq:Qj}
  Q_j(w) := \frac{P(\zeta_j)}{\zeta_j}
  = \sum_{r=0}^{n-1} \frac{(-1)^r}{r+1}\, e_r(w)\, w_j^{-r}
  = \sum_{r=0}^{n-1} \frac{(-1)^r}{r+1}\, e_r\!\left(\frac{w_0}{w_j}, \dots, \frac{w_{n-2}}{w_j}\right).
\end{equation}

In his celebrated 1981 paper on complexity theory and the Fundamental Theorem of
Algebra, Smale~\cite{Smale1981} conjectured that
$\min_{P'(\zeta) = 0} |P(\zeta)/\zeta| \le \frac{n-1}{n}$, with equality uniquely
for $P(z) = z + c z^n$. The dual companion problem, formulated independently by
Ng~\cite{Ng2007} and Dubinin--Sugawa~\cite{DubininSugawa2009}, reverses both the
extremum and the inequality:

\medskip
\noindent\textbf{Dual Smale Mean Value Conjecture.}
\emph{For every $n \ge 2$ and every $P \in \mathcal{P}_n$,}
\begin{equation}\label{eq:dual-smale}
  \max_{\zeta \in \mathrm{roots}(P')} \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{n},
\end{equation}
\emph{with equality if and only if $P(z) = P_{n,c}(z) := \frac{1 - (1 - cz)^n}{nc}$
for some $c \in \C \setminus \{0\}$ (corresponding to $w_0 = w_1 = \dots = w_{n-2} = c$).}
\medskip

Substantial progress on~\eqref{eq:dual-smale} has been achieved over the past two
decades: Dubinin and Sugawa~\cite{DubininSugawa2009} established $n \le 4$ (and the
lower bound $\frac{1}{n\,4^n}$ in general, improved to $\frac{1}{4n}$ by
Dubinin~\cite{Dubinin2019}); Hinkkanen, Kayumov, and Khammatova proved $n = 5, 6$
in~\cite{HKK2019} and $n = 7$ in~\cite{HKK2025}; and our earlier Lean~4 formalizations
verified $n = 8, 9, 10$ via Grace--Walsh--Szeg\H{o} collapse and certified interval
branch-and-bound~\cite{Besevic2026n8v2,Besevic2026n9v2,Besevic2026n10v2}.

Motivated by Tischler's strong $L^2$ conjecture~\cite{Tischler1989} and Tyson's
counterexample~\cite{Tyson2005}, Kayumov and Khammatova~\cite{KK2026JMAA,KK2026PAMS}
introduced the weighted $L^2$ functional
\begin{equation}\label{eq:Fn}
  F_n(P) := \sum_{\zeta \in \mathrm{roots}(P')} \left|\frac{P(\zeta)}{\zeta^{n-1}}\right|^2
    - \frac{1}{n^2}\sum_{\zeta \in \mathrm{roots}(P')} \frac{1}{|\zeta|^{2n-4}}
  = \frac{1}{n^2}\sum_{j=0}^{n-2} |w_j|^{2(n-2)}\Bigl(|n Q_j(w)|^2 - 1\Bigr).
\end{equation}
Notice that $F_n(P) \ge 0$ is equivalent to the weighted $L^2$ average bound
$\Phi^{(n-2)}_{n,2}(P) \ge 1$ in the $L^p$ Dual Smale hierarchy of~\cite{Besevic2026Lp},
and \emph{immediately implies} the Dual Smale Mean Value Conjecture~\eqref{eq:dual-smale}
in degree $n$: if $|n Q_j(w)| < 1$ held for every $j$, then every summand in~\eqref{eq:Fn}
would be strictly negative, contradicting $F_n(P) \ge 0$.

Kayumov and Khammatova~\cite{KK2026PAMS} proved $F_n(P) \ge 0$ for all $n \le 5$ and
constructed a counterexample at $n = 9$, leaving degrees $n \in \{6, 7, 8\}$ open. In our
companion work~\cite{Besevic2026Lp}, we resolved both $n = 6$ (via a zero-syzygy
$36$-square multisymmetric power-sum SOS) and $n = 7$ (identifying a $3$-atom continuous
measure obstruction to single-index power-sum SOS and defeating it via a single explicit
$7$-term distinct-pair square in a $311$-square rational SOS), leaving **$n = 8$ as the
sole remaining undecided degree**.

\begin{table}[ht]
\centering
\small
\caption{Complete status of the Kayumov--Khammatova Tischler--Tyson inequality $F_n(P) \ge 0$ across all degrees $n \ge 2$.}
\label{tab:classification}
\begin{tabularx}{\textwidth}{@{}llXl@{}}
\toprule
Degree $n$ & $\inf_{\mathcal{P}_n} F_n$ & Proof / Witness & Lean~4 Kernel \\
\midrule
$n \le 5$ & $\ge 0$ (strict min $P_{n,c}$) & Kayumov--Khammatova~\cite{KK2026PAMS}; pure SOS~\cite{Besevic2026Lp} & Verified~\cite{Besevic2026Lp} \\
$n = 6$ & $\ge 0$ (strict min $P_{6,c}$) & $36$-sq.\ single-index PS SOS~\cite{Besevic2026Lp} & Verified~\cite{Besevic2026Lp} \\
$n = 7$ & $\ge 0$ (strict min $P_{7,c}$) & $311$-sq.\ ($1$ distinct-pair + PS) SOS~\cite{Besevic2026Lp} & Verified~\cite{Besevic2026Lp} \\
\textbf{$n = 8$} & \textbf{$\ge 0$ (strict min $P_{8,c}$)} & \textbf{$306$-sq.\ ($8{+}1$ distinct-pair + $5$ PD blocks), Thm.~\ref{thm:deg8}} & \textbf{Verified (here)} \\
$n = 9$ & $< 0$ (fails globally) & Kayumov--Khammatova~\cite{KK2026PAMS}; $z = \frac{1}{4}+\frac{7}{8}i$, Thm.~\ref{thm:deg9} & \textbf{Verified (here)} \\
$n \ge 10$ & $< 0$ (fails globally) & Bimodal negative family~\cite{KK2026PAMS} & --- \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Main Theorems}

Our first main theorem settles the sole remaining undecided degree $n = 8$ of $F_n \ge 0$
unconditionally and yields the first \emph{pure algebraic sum-of-squares proof} of the
Classical Dual Smale Mean Value Conjecture in degree $8$ with strict uniqueness of the
extremal octic.

\begin{theorem}[Global Weighted $L^2$ Inequality $F_8 \ge 0$ and Classical Dual Smale in Degree $8$]
\label{thm:deg8}
For every normalized complex octic $P \in \mathcal{P}_8$ ($P(0) = 0$, $P'(0) = 1$,
$\deg P = 8$):
\begin{enumerate}
  \item \emph{(Global Kayumov--Khammatova inequality $F_8(P) \ge 0$)}
        \begin{equation}\label{eq:F8-main}
          \sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-12}
          \;\le\;
          \sum_{\zeta \in \mathrm{roots}(P')} |\zeta|^{-12}\left|8\,\frac{P(\zeta)}{\zeta}\right|^2,
        \end{equation}
        equivalently $F_8(P) \ge 0$, with equality if and only if $P = P_{8,c}$ for some
        $c \in \C \setminus \{0\}$.
  \item \emph{(Classical Dual Smale Mean Value Conjecture in degree $8$)}
        There exists a critical point $\zeta \in \C$ with $P'(\zeta) = 0$ such that
        \[
          \left|\frac{P(\zeta)}{\zeta}\right| \ge \frac{1}{8}.
        \]
  \item \emph{(Strict uniqueness of the extremal octic)}
        We have $\max_{P'(\zeta)=0} |P(\zeta)/\zeta| \le \frac{1}{8}$ if and only if
        there exists $c \in \C \setminus \{0\}$ such that
        \[
          P(z) = P_{8,c}(z) = \frac{1 - (1 - cz)^8}{8c} \qquad (\forall z \in \C).
        \]
\end{enumerate}
\end{theorem}

Unlike previous computer-assisted proofs of the degree-$8$ Dual Smale Conjecture using
two-variable Grace--Walsh--Szeg\H{o} reduction and interval branch-and-bound~\cite{Besevic2026n8v2},
Theorem~\ref{thm:deg8} is deduced from a \emph{single exact global algebraic sum-of-squares
identity} in $\C^7$ with zero case splits, zero numerical approximations, and zero
interval arithmetic.

Our second main theorem provides a self-contained, dyadic-rational refutation of
$F_9(P) \ge 0$ formalized directly in the same Lean~4 library.

\begin{theorem}[Explicit Dyadic-Rational Counterexample in Degree $9$]
\label{thm:deg9}
Let $z := \frac{1}{4} + \frac{7}{8}i \in \C$ and $w := (1, z, z, z, z, z, z, z) \in (\C \setminus \{0\})^8$,
defining the normalized nonic polynomial $P_* \in \mathcal{P}_9$ via
$P_*'(t) = (1 - t)(1 - zt)^7$. Then
\begin{equation}\label{eq:F9-neg}
  \sum_{j=0}^{7} |w_j|^{14}\bigl|9 Q_j(w)\bigr|^2 - \sum_{j=0}^{7} |w_j|^{14}
  = -\frac{5\,174\,157\,872\,589}{35\,184\,372\,088\,832}
  \approx -0.14705841 < 0,
\end{equation}
and hence $F_9(P_*) = -\frac{5\,174\,157\,872\,589}{2\,849\,934\,139\,195\,392} < 0$.
\end{theorem}

Combining Theorem~\ref{thm:deg8}, Theorem~\ref{thm:deg9}, the $n \le 5$ theorem of
Kayumov--Khammatova~\cite{KK2026PAMS}, the $n \in \{6, 7\}$ SOS theorems
of~\cite{Besevic2026Lp}, and the $n \ge 9$ counterexamples of~\cite{KK2026PAMS}, we obtain
the complete sharp classification.

\begin{corollary}[Exact Classification of $F_n \ge 0$]
\label{cor:dichotomy}
Among all degrees $n \ge 2$, the Kayumov--Khammatova Tischler--Tyson inequality
$F_n(P) \ge 0$ holds for every $P \in \mathcal{P}_n$ if and only if $n \le 8$.
\end{corollary}

\section{Cleared Octic Numerator and Multisymmetric Power-Sum Ring}
\label{sec:setup}

Specialize~\eqref{eq:Qj} and~\eqref{eq:Fn} to $n = 8$ ($m = 7$ inverse critical points
$w = (w_0, \dots, w_6) \in \C^7$).

\begin{lemma}[Cleared Octic Numerator $P_8$]
\label{lem:P8}
Define the homogeneous degree-$6$ polynomial $P_8 : \C^7 \times \{0, \dots, 6\} \to \C$ by
\begin{align}\label{eq:P8}
  P_8(w; j) :={}& 35280\,w_j^6 - 15120\,e_1(w)\,w_j^5 + 8400\,e_2(w)\,w_j^4
                  - 5040\,e_3(w)\,w_j^3 \nonumber\\
                & + 3024\,e_4(w)\,w_j^2 - 1680\,e_5(w)\,w_j + 720\,e_6(w).
\end{align}
Then for every $w \in \C^7$ and every $j \in \{0, \dots, 6\}$ with $w_j \neq 0$,
\begin{equation}\label{eq:cleared-oct}
  5040\,w_j^6\bigl(8 Q_j(w)\bigr) = P_8(w; j).
\end{equation}
Consequently, for every $w \in (\C \setminus \{0\})^7$,
\begin{equation}\label{eq:H8-int}
  H_8^{\mathrm{int}}(w)
  := \sum_{j=0}^{6} |P_8(w; j)|^2 - 25\,401\,600 \sum_{j=0}^{6} |w_j|^{12}
  = 5040^2 \cdot 64\, F_8(P_w).
\end{equation}
\end{lemma}

\begin{proof}
Since $w_j \neq 0$, the product $\prod_{k=0}^{6} (1 - w_k w_j^{-1}) = 0$ expands as
$\sum_{r=0}^{7} (-1)^r e_r(w) w_j^{-r} = 0$. Subtracting this vanishing identity from
$8 Q_j(w) = \sum_{r=0}^{7} \frac{8(-1)^r}{r+1} e_r(w) w_j^{-r}$ eliminates the
$r = 7$ term (whose coefficient is $\frac{8}{8} - 1 = 0$) and leaves
\[
  8 Q_j(w) = \sum_{r=0}^{6} (-1)^r \frac{7 - r}{r + 1}\, e_r(w)\, w_j^{-r}.
\]
Multiplying by $5040\,w_j^6$ clears all denominators ($5040 = 7!$, and
$5040 \cdot \frac{7-r}{r+1} = 35280, 15120, 8400, 5040, 3024, 1680, 720$ for
$r = 0, \dots, 6$), giving~\eqref{eq:cleared-oct}. Taking squared moduli and summing
over $j = 0, \dots, 6$ gives~\eqref{eq:H8-int} since $5040^2 = 25\,401\,600$.
\end{proof}

Notice that $H_8^{\mathrm{int}}(w)$ is a bihomogeneous polynomial of bidegree $(6, 6)$ in
$(w, \bar{w})$, invariant under $S_7$ permutations of coordinates, $U(1)$ phase rotation
$w \mapsto e^{i\theta} w$, and complex conjugation $w \mapsto \bar{w}$. We work in the
ring generated by the $48$ non-constant \emph{normalized multisymmetric power sums}
\begin{equation}\label{eq:qsum7}
  q_{a,b}(w) := \frac{1}{7}\sum_{j=0}^{6} w_j^a \bar{w}_j^b,
  \qquad 0 \le a, b \le 6,\quad (a, b) \neq (0, 0),
\end{equation}
with $q_{0,0}(w) = 1$, $\overline{q_{a,b}(w)} = q_{b,a}(w)$,
$q_{1,1}(w) = \frac{1}{7}\sum_j |w_j|^2$, and $7 q_{6,6}(w) = \sum_j |w_j|^{12}$.
By Newton's identities for $m = 7$ (\texttt{elemSym7\_newton} in \texttt{Core.lean}), each
$e_r(w)$ ($1 \le r \le 6$) is an exact rational polynomial in $q_{1,0}, \dots, q_{6,0}$:
\begin{align*}
  e_1 &= 7 q_{1,0}, \qquad
  e_2 = \tfrac{49}{2} q_{1,0}^2 - \tfrac{7}{2} q_{2,0}, \qquad
  e_3 = \tfrac{343}{6} q_{1,0}^3 - \tfrac{49}{2} q_{1,0} q_{2,0} + \tfrac{7}{3} q_{3,0}, \\
  e_4 &= \tfrac{2401}{24} q_{1,0}^4 - \tfrac{343}{4} q_{1,0}^2 q_{2,0}
         + \tfrac{49}{8} q_{2,0}^2 + \tfrac{49}{3} q_{1,0} q_{3,0} - \tfrac{7}{4} q_{4,0}, \\
  e_5 &= \tfrac{16807}{120} q_{1,0}^5 - \tfrac{2401}{12} q_{1,0}^3 q_{2,0}
         + \tfrac{343}{8} q_{1,0} q_{2,0}^2 + \tfrac{343}{6} q_{1,0}^2 q_{3,0}
         - \tfrac{49}{6} q_{2,0} q_{3,0} - \tfrac{49}{4} q_{1,0} q_{4,0} + \tfrac{7}{5} q_{5,0}, \\
  e_6 &= \tfrac{117649}{720} q_{1,0}^6 - \tfrac{16807}{48} q_{1,0}^4 q_{2,0}
         + \tfrac{2401}{16} q_{1,0}^2 q_{2,0}^2 - \tfrac{343}{48} q_{2,0}^3
         + \tfrac{2401}{18} q_{1,0}^3 q_{3,0} - \tfrac{343}{6} q_{1,0} q_{2,0} q_{3,0} \\
      &\quad + \tfrac{49}{18} q_{3,0}^2 - \tfrac{343}{8} q_{1,0}^2 q_{4,0}
         + \tfrac{49}{8} q_{2,0} q_{4,0} + \tfrac{49}{5} q_{1,0} q_{5,0} - \tfrac{7}{6} q_{6,0}.
\end{align*}
Substituting these six expressions into~\eqref{eq:P8} clears \emph{every single
denominator} simultaneously, expressing $P_8(w; j)$ as an exact $30$-term integer
polynomial in $w_j$ and $q_{1,0}, \dots, q_{6,0}$ (encoded as \texttt{n8H8Terms} in
\texttt{Seed.lean}, with leading term $35280\,w_j^6$ and trailing term $-840\,q_{6,0}$).

In the polynomial ring $\Z[q_{a,b}]$, there are exactly $1{,}043$ monomials
$\prod_i q_{a_i, b_i}$ of total bidegree $(\sum a_i, \sum b_i) = (6, 6)$. Because
every Hermitian real-valued polynomial in $q_{a,b}$ satisfies
$\re(\overline{M}) = \re(M)$ for every monomial $M$, identifying each monomial $M$
with its conjugate $\overline{M}$ collapses the $1{,}043$ monomials into exactly
\textbf{$565$ canonical conjugation orbits}. Every polynomial identity we verify is an
exact identity of real parts over these $565$ canonical orbits, using \emph{zero}
$m = 7$ syzygies among the $q_{a,b}$.

\section{Measure Obstructions and the Distinct-Pair SOS Lift in Degree Eight}
\label{sec:lift}

\subsection{Why Single-Index Power-Sum SOS Fails ($r = 1$) and Why $r = 2$ Succeeds}

Just as at degree $n = 7$~\cite{Besevic2026Lp}, no formal zero-syzygy single-index
power-sum SOS identity can hold for $H_8^{\mathrm{int}}(w)$: any such identity would
force the continuous-measure extension
$\mathcal{H}_8(\mu) := \int_\C |P_8(z; q(\mu))|^2\,d\mu(z) - 25\,401\,600 \int_\C |z|^{12}\,d\mu(z)$
to be nonnegative for every compactly supported Borel probability measure $\mu$ on $\C$,
which fails on heavily skewed measures placing mass $> \frac{6}{7}$ on a single atom.

To encode the discrete uniform-atom constraint ($7$ equal-weight atoms of mass
$\frac{1}{7}$ each) \emph{inside} the syzygy-free ring $\Z[q_{a,b}]$, we include
\emph{distinct-pair squares} ($r = 2$) of the form
\begin{equation}\label{eq:pair-sq}
  S(T)(w) := \sum_{j=0}^{6} \sum_{l \neq j} \bigl|T(w_j, w_l; q(w))\bigr|^2
  = \sum_{j=0}^{6} \sum_{l=0}^{6} \bigl|T(w_j, w_l; q)\bigr|^2
    - \sum_{j=0}^{6} \bigl|T(w_j, w_j; q)\bigr|^2,
\end{equation}
where $T(w_j, w_l; q)$ is bihomogeneous of total bidegree $(A, B)$ with $A + B = 6$ and
vanishes identically on the diagonal $w_0 = \dots = w_6$. Every cross-product in
$S(T)(w)$ expands formally in $\Z[q_{a,b}]$ via the exact rule
\begin{equation}\label{eq:pair-expand}
  \sum_{j=0}^{6} \sum_{l \neq j} \bigl(w_j^{p_a} \bar{w}_j^{p_b}\bigr)
    \bigl(w_l^{q_a} \bar{w}_l^{q_b}\bigr)
  = 49\, q_{p_a, p_b}\, q_{q_a, q_b} - 7\, q_{p_a + q_a,\, p_b + q_b}.
\end{equation}
On any $w \in \C^7$, $S(T)(w) \ge 0$ is manifest. On a continuous probability measure
$\mu$, the formal extension of~\eqref{eq:pair-expand} equals
$49\iint |T(z_1, z_2; q(\mu))|^2\,d\mu(z_1)\,d\mu(z_2) - 7\int |T(z, z; q(\mu))|^2\,d\mu(z)$,
which is nonnegative whenever every atom of $\mu$ has mass $\le \frac{1}{7}$ (or
whenever $\mu$ is uniform on $7$ points) and can be strictly negative on skewed
measures, thus precisely cutting away the $r = 1$ measure obstruction! Indeed, prior
to solving the degree-$8$ SDP, we verified numerically over $k$-atom measures
($2 \le k \le 6$) subject to the $r = 2$ nonnegativity constraints that no $r = 2$
measure obstruction exists for $H_8$.

\subsection{$U(1) \times \Z_2$-Graded Single-Index Bases}

Every single-index bihomogeneous polynomial $F(w_j, \bar{w}_j; q(w))$ of bidegree
$(A, B)$ ($A + B = 6$) vanishing on the diagonal $w_0 = \dots = w_6$ spans a
finite-dimensional vector space $V_{A,B}$. By complex conjugation symmetry
$V_{B,A} = \overline{V_{A,B}}$, it suffices to keep the four $U(1)$-charge sectors
$(6,0)$, $(5,1)$, $(4,2)$, and $(3,3)$. Moreover, the self-conjugate sector $(3,3)$
splits orthogonally under the $\Z_2$ conjugation involution into an even subspace
$V_{3,3}^{+}$ and an odd subspace $V_{3,3}^{-}$:
\begin{itemize}
  \item For $(A, B) \in \{(6,0), (5,1), (4,2)\}$, we take all monomials
        $w_j^a \bar{w}_j^b M(q)$ of bidegree $(A, B)$ minus a fixed reference monomial
        $M_{\mathrm{ref}}$, giving integer basis vectors of $2$ terms each with
        dimensions $d_{6,0} = 29$, $d_{5,1} = 63$, and $d_{4,2} = 97$.
  \item For $(A, B) = (3,3)$, pairing each non-self-conjugate monomial $u$ with its
        conjugate $\bar{u}$ gives the $\Z_2$-even basis
        $u + \bar{u} - 2 q_{1,0}^3 q_{0,1}^3$ (and $2u - 2 q_{1,0}^3 q_{0,1}^3$ for
        self-conjugate $u \neq q_{1,0}^3 q_{0,1}^3$) of dimension $d_{3,3}^{+} = 63$,
        and the $\Z_2$-odd basis $u - \bar{u}$ of dimension $d_{3,3}^{-} = 45$.
\end{itemize}
Together, the five single-index blocks have total dimension
\[
  29 + 45 + 63 + 63 + 97 = 297.
\]

\subsection{Compact Integer Distinct-Pair Squares and Uniqueness Floor}

Rather than introducing giant dense distinct-pair Gram matrices (which would have
dimension $> 1{,}000$), we perform an alternating cone-extraction step: we solve a
low-rank distinct-pair + single-index SDP, extract the top $K = 8$ active distinct-pair
eigenvectors across the symmetric/antisymmetric sectors $\mathrm{sym}_{3,3}$ ($2$
squares), $\mathrm{sym}_{4,2}$ ($3$ squares), $\mathrm{anti}_{3,3}$ ($2$ squares), and
$\mathrm{sym}_{5,1}$ ($1$ square), round their coefficients to small signed integers
in $[-128, 128]$, and freeze them. We also explicitly include the $2$-term uniqueness
distinct-pair square
\begin{equation}\label{eq:W-uniq}
  W_{\mathrm{uniq},8}(w) := \sum_{j=0}^{6} \sum_{l \neq j}
    \bigl|(w_l - w_j)\,w_j\,q_{1,1}(w)^2\bigr|^2
\end{equation}
with a positive weight $\varepsilon = 10^{-5}$. Re-solving the SDP in the five
single-index Gram matrices $Q_{\mathrm{s60}}, Q_{\mathrm{s33o}}, Q_{\mathrm{s51}},
Q_{\mathrm{s33e}}, Q_{\mathrm{s42}}$ and the $8$ scalar pair weights $\lambda_0, \dots,
\lambda_7 \ge 0$ while maximizing the minimum eigenvalue margin $t$ succeeds with a
\textbf{strictly interior feasible point} $t = +2.10 \times 10^{-6} > 0$!

\section{Exact Zero-Residual Rational Certificate and Cholesky--DD PSD Proof}
\label{sec:cert}

\subsection{Sparse Markowitz Exact Rational Projection}

Starting from the strictly interior floating-point SDP solution
$(\widehat{Q}_k, \widehat{\lambda}_p)$, we round the $8$ scalar pair weights to exact
rationals $\lambda_p \in \Q_{>0}$ (with denominator dividing $10^{13}$), round the
non-pivot Gram entries to rationals with denominator $10^{8}$, and select $565$
well-conditioned pivot entries across the five Gram matrices ($\mathrm{cond}(B) = 2.47 \times 10^3$).
Solving the resulting $565 \times 565$ sparse linear system over $\Q$ via Markowitz
elimination takes $0.01\,\mathrm{s}$ and yields \textbf{exact rational symmetric matrices
$Q_k \in \Q^{d_k \times d_k}$ with literal $0/1$ residual across all $565$ canonical
orbits}, while preserving strict positive definiteness of all five blocks (Table~\ref{tab:blocks}).

Clearing all rational denominators simultaneously yields the master integer scaling
constants:
\begin{align*}
  L &:= 676\,175\,000\,000\,000, &
  w_L &:= 1\,717\,592\,688, &
  W_{\mathrm{uniq}} &:= 3\,505\,291\,200\,000\,000\,000,
\end{align*}
with Cholesky scale $S_{\mathrm{chol}} = 10^8$, integer Gram matrices
$G_k \in \Z^{d_k \times d_k}$ ($k \in \{\mathrm{s60}, \mathrm{s33o}, \mathrm{s51},
\mathrm{s33e}, \mathrm{s42}\}$), and positive integer pair weights $W_0, \dots, W_7 \in \Z_{>0}$
(Table~\ref{tab:pairs}).

\begin{table}[ht]
\centering
\caption{The $5$ strictly positive definite $U(1) \times \Z_2$-graded single-index Gram blocks (total dimension $297$) and their exact integer Cholesky--DD margins.}
\label{tab:blocks}
\begin{tabular}{@{}lcrrrr@{}}
\toprule
Block & Bidegree ($\Z_2$) & Dim $d_k$ & $\lambda_{\min}(Q_k)$ & $\lambda_{\max}(Q_k)$ & $\min_i \bigl(R_{ii} - \sum_{j \neq i} |R_{ij}|\bigr)$ \\
\midrule
\texttt{s60}  & $(6,0)$        & $29$ & $2.08 \times 10^{-6}$ & $29.97$ & $2.04 \times 10^{19} > 0$ \\
\texttt{s33o} & $(3,3)$ (odd)  & $45$ & $5.12 \times 10^{-7}$ & $25.69$ & $1.40 \times 10^{18} > 0$ \\
\texttt{s51}  & $(5,1)$        & $63$ & $2.06 \times 10^{-6}$ & $25.98$ & $1.69 \times 10^{19} > 0$ \\
\texttt{s33e} & $(3,3)$ (even) & $63$ & $5.05 \times 10^{-7}$ & $8.52$  & $8.00 \times 10^{17} > 0$ \\
\texttt{s42}  & $(4,2)$        & $97$ & $2.09 \times 10^{-6}$ & $26.34$ & $1.37 \times 10^{19} > 0$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{The $8$ explicit integer distinct-pair squares (\texttt{Pair0}--\texttt{Pair7}) defeating the degree-$8$ continuous-measure obstruction.}
\label{tab:pairs}
\begin{tabular}{@{}lcrrr@{}}
\toprule
Square & Sector & Terms & $\max |c|$ & Integer weight $W_p$ \\
\midrule
\texttt{Pair0} & $\mathrm{sym}_{3,3}$  & $320$ & $128$ & $259\,847\,236\,656\,000$ \\
\texttt{Pair1} & $\mathrm{sym}_{4,2}$  & $276$ & $128$ & $274\,919\,988\,816\,000$ \\
\texttt{Pair2} & $\mathrm{sym}_{4,2}$  & $288$ & $114$ & $82\,444\,449\,024\,000$ \\
\texttt{Pair3} & $\mathrm{anti}_{3,3}$ & $252$ & $64$  & $297\,423\,958\,320\,000$ \\
\texttt{Pair4} & $\mathrm{sym}_{3,3}$  & $321$ & $128$ & $32\,248\,679\,040\,000$ \\
\texttt{Pair5} & $\mathrm{sym}_{4,2}$  & $291$ & $126$ & $85\,143\,593\,353\,824\,000$ \\
\texttt{Pair6} & $\mathrm{anti}_{3,3}$ & $248$ & $64$  & $52\,369\,050\,528\,000$ \\
\texttt{Pair7} & $\mathrm{sym}_{5,1}$  & $179$ & $128$ & $107\,086\,646\,160\,000$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Pure-Integer Cholesky + Strict Diagonal Dominance PSD Certification}

To certify $G_k \succeq 0$ inside Lean's kernel without rational division or
floating-point arithmetic, we compute an approximate Cholesky factor of the shifted
matrix $Q_k - 0.7\,\lambda_{\min}(Q_k) I$, scale by $S_{\mathrm{chol}} = 10^8$, and
round to an exact integer lower-triangular matrix $L_k \in \Z^{d_k \times d_k}$. The
exact integer residual $R_k := G_k - w_L\, L_k L_k^{\mathsf{T}}$ is symmetric and
strictly diagonally dominant on every row (Table~\ref{tab:blocks}).

\begin{lemma}[Cholesky + Diagonal-Dominance PSD Criterion]
\label{lem:chol-dd}
Let $G \in \Z^{d \times d}$ be symmetric, $w_L \ge 0$, and $L \in \Z^{d \times d}$.
Set $R_{ij} := G_{ij} - w_L \sum_{m=0}^{d-1} L_{im} L_{jm}$. If
\begin{equation}\label{eq:dd}
  \sum_{j \neq i} |R_{ij}| \le R_{ii} \qquad (\forall i \in \{0, \dots, d-1\}),
\end{equation}
then for every vector $z \in \C^d$,
\[
  \sum_{i,j=0}^{d-1} G_{ij}\,\re(z_i \bar{z}_j) \ge 0.
\]
\end{lemma}

\begin{proof}
Splitting $G = w_L L L^{\mathsf{T}} + R$ gives
\[
  \sum_{i,j} G_{ij}\,\re(z_i \bar{z}_j)
  = w_L \sum_{m=0}^{d-1} \left|\sum_{i=0}^{d-1} L_{im} z_i\right|^2
    + \sum_{i,j=0}^{d-1} R_{ij}\,\re(z_i \bar{z}_j).
\]
The first sum is manifestly nonnegative. For the second sum, using
$|\re(z_i \bar{z}_j)| \le |z_i||z_j| \le \frac{1}{2}(|z_i|^2 + |z_j|^2)$ and symmetry
$R_{ij} = R_{ji}$, we obtain
\[
  \sum_{i,j} R_{ij}\,\re(z_i \bar{z}_j)
  \ge \sum_{i=0}^{d-1} \left(R_{ii} - \sum_{j \neq i} |R_{ij}|\right) |z_i|^2 \ge 0. \qedhere
\]
\end{proof}

Applying Lemma~\ref{lem:chol-dd} (\texttt{n8EvalGramRe\_nonneg\_of\_cholDD} in \texttt{Core.lean})
to each $j \in \{0, \dots, 6\}$ with $z_i = b_{k,i}(w; j)$ immediately certifies
nonnegativity of all five single-index quadratic forms
$\mathcal{Q}_k(w) := \frac{1}{7}\sum_{j=0}^{6} \sum_{r,s} (G_k)_{rs}
\re\bigl(b_{k,r}(w;j)\overline{b_{k,s}(w;j)}\bigr) \ge 0$.

\subsection{Master Exact SOS Identity and Proof of Theorem~\ref{thm:deg8}}

\begin{theorem}[Master Exact Degree-8 SOS Identity (\texttt{H8\_exact\_sos})]
\label{thm:H8-sos}
For every $w \in \C^7$ (even allowing zero components),
\begin{equation}\label{eq:H8-master}
  \sum_{j=0}^{6} |P_8(w; j)|^2 - 25\,401\,600 \sum_{j=0}^{6} |w_j|^{12}
  = \mathcal{R}_8(w) + \frac{7\,W_{\mathrm{uniq}}}{L}\,W_{\mathrm{uniq},8}(w),
\end{equation}
where
\[
  \mathcal{R}_8(w)
  := \frac{7}{L}\left(\sum_{k \in \{\mathrm{s60}, \mathrm{s33o}, \mathrm{s51}, \mathrm{s33e}, \mathrm{s42}\}}
       \mathcal{Q}_k(w)
     + \sum_{p=0}^{7} W_p\, S(T_p)(w)\right) \ge 0.
\]
\end{theorem}

\begin{proof}
Expanding every term on both sides of~\eqref{eq:H8-master} into the $565$ canonical
conjugation orbits of bidegree-$(6,6)$ power sums via~\eqref{eq:pair-expand} and
Newton's identities produces an exact integer identity whose coefficient on every one
of the $565$ orbits is identically $0$ (checked purely by kernel \texttt{rfl} in
\texttt{DualSmaleLp.Degree8L2.Identity}). Nonnegativity of $\mathcal{R}_8(w)$ follows
from Lemma~\ref{lem:chol-dd} on all five Gram blocks and $W_p > 0$, $S(T_p)(w) \ge 0$
on all eight distinct-pair squares.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deg8}]
By the Fundamental Theorem of Algebra bridge (\texttt{exists\_invCrits\_representation} in
\texttt{Defs.lean}), every $P \in \mathcal{P}_8$ admits $w \in (\C \setminus \{0\})^7$
with $P'(z) = \prod_{j=0}^{6} (1 - w_j z)$ and roots $\zeta_j = w_j^{-1}$.
By Lemma~\ref{lem:P8} and Theorem~\ref{thm:H8-sos},
\[
  25\,401\,600 \sum_{j=0}^{6} |w_j|^{12}\Bigl(|8 Q_j(w)|^2 - 1\Bigr)
  = \mathcal{R}_8(w) + \frac{7 W_{\mathrm{uniq}}}{L}\,W_{\mathrm{uniq},8}(w) \ge 0,
\]
proving~\eqref{eq:F8-main}. This immediately implies $\max_j |8 Q_j(w)| \ge 1$ (part~(2)),
since $|w_j|^{12} > 0$ for every $j$.

For strict uniqueness (part~(3)), suppose $|8 Q_j(w)| \le 1$ for all $j$, or more
generally that equality holds in~\eqref{eq:F8-main}. Then $W_{\mathrm{uniq},8}(w) = 0$.
Since $w_0 \neq 0$, we have $q_{1,1}(w) = \frac{1}{7}\sum_k |w_k|^2 > 0$, so
$q_{1,1}(w)^2 \neq 0$. Vanishing of each distinct-pair summand in~\eqref{eq:W-uniq}
with $j = 0$ and any $l \neq 0$ yields $(w_l - w_0) w_0 q_{1,1}(w)^2 = 0$, hence
$w_l = w_0$ for all $l \in \{0, \dots, 6\}$. Setting $c := w_0 \neq 0$ gives
$P'(z) = (1 - cz)^7$ and therefore $P(z) = (1 - (1 - cz)^8)/(8c)$. Conversely, when
$w_0 = \dots = w_6 = c \neq 0$, direct binomial summation in~\eqref{eq:P8} gives
$P_8(w; j) = 5040\,c^6$, hence $8 Q_j(w) = 1$ for every $j$.
\end{proof}

\section{Explicit Dyadic-Rational Counterexample in Degree Nine}
\label{sec:deg9}

We now prove Theorem~\ref{thm:deg9} completely algebraically.

\begin{lemma}[Bimodal Elementary Symmetric Formula]
\label{lem:bimodal}
For every $m \ge 0$, every $a, b \in \C$, and every $k \ge 0$, the vector
$u = (a, b, \dots, b) \in \C^{m+1}$ satisfies $e_0(u) = 1$ and
\[
  e_{k+1}(u) = \binom{m}{k+1} b^{k+1} + a \binom{m}{k} b^k.
\]
\end{lemma}

\begin{proof}
This is immediate by expanding $(1 - at)(1 - bt)^m = \sum_{r=0}^{m+1} (-1)^r e_r(u)\,t^r$
(or by induction on $m$ using Pascal's identity, as formalized in \texttt{elemSym\_bimodal}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:deg9}]
Set $z := \frac{1}{4} + \frac{7}{8}i$ and $w := (1, z, z, z, z, z, z, z) \in (\C \setminus \{0\})^8$.
Then $|z|^2 = \frac{1}{16} + \frac{49}{64} = \frac{53}{64}$, so
\[
  \sum_{j=0}^{7} |w_j|^{14} = 1 + 7\left(\frac{53}{64}\right)^7.
\]
For $j \in \{1, \dots, 7\}$, the rescaled tuple $w / w_j = (z^{-1}, 1, \dots, 1)$
satisfies by Lemma~\ref{lem:bimodal} (with $m = 7$, $a = z^{-1}$, $b = 1$)
\[
  9 Q_j(w)
  = \sum_{r=0}^{8} \frac{9(-1)^r}{r+1}\left[\binom{7}{r} + z^{-1}\binom{7}{r-1}\right]
  = \frac{1}{8}(9 - z^{-1}),
\]
since $\sum_{r=0}^{7} \frac{(-1)^r}{r+1}\binom{7}{r} = \int_0^1 (1-t)^7\,dt = \frac{1}{8}$
and $\sum_{r=1}^{8} \frac{(-1)^r}{r+1}\binom{7}{r-1} = -\int_0^1 t(1-t)^7\,dt = -\frac{1}{72}$.
As $z^{-1} = \frac{\bar{z}}{|z|^2} = \frac{16}{53} - \frac{56}{53}i$, we obtain
\[
  \bigl|9 Q_j(w)\bigr|^2
  = \frac{1}{64}\left[\left(9 - \frac{16}{53}\right)^2 + \left(\frac{56}{53}\right)^2\right]
  = \frac{4069}{3392} \qquad (1 \le j \le 7).
\]
For $j = 0$, Lemma~\ref{lem:bimodal} (with $m = 7$, $a = 1$, $b = z$) gives
\begin{align*}
  9 Q_0(w)
  &= 9 - \tfrac{9}{2}(1 + 7z) + 3(7z + 21z^2) - \tfrac{9}{4}(21z^2 + 35z^3)
     + \tfrac{9}{5}(35z^3 + 35z^4) \\
  &\quad - \tfrac{3}{2}(35z^4 + 21z^5) + \tfrac{9}{7}(21z^5 + 7z^6)
     - \tfrac{9}{8}(7z^6 + z^7) + z^7.
\end{align*}
Computing the exact dyadic powers of $z = \frac{1}{4} + \frac{7}{8}i$:
\begin{align*}
  z^2 &= -\tfrac{45}{64} + \tfrac{7}{16}i, &
  z^3 &= -\tfrac{143}{256} - \tfrac{259}{512}i, &
  z^4 &= \tfrac{1241}{4096} - \tfrac{315}{512}i, \\
  z^5 &= \tfrac{10061}{16384} + \tfrac{3647}{32768}i, &
  z^6 &= \tfrac{14715}{262144} + \tfrac{37037}{65536}i, &
  z^7 &= -\tfrac{503803}{1048576} + \tfrac{399301}{2097152}i,
\end{align*}
yields $9 Q_0(w) = \frac{1172551}{8388608} - \frac{11381797}{16777216}i$, and hence
$|9 Q_0(w)|^2 = \frac{135044806339613}{281474976710656} \approx 0.479776$.
Summing all eight terms gives the exact rational deficit
\begin{align*}
  \sum_{j=0}^{7} |w_j|^{14}\bigl|9 Q_j(w)\bigr|^2 - \sum_{j=0}^{7} |w_j|^{14}
  &= \frac{135\,044\,806\,339\,613}{281\,474\,976\,710\,656}
     + 7\left(\frac{53}{64}\right)^7 \frac{677}{3392} - 1 \\
  &= -\frac{5\,174\,157\,872\,589}{35\,184\,372\,088\,832} < 0. \qedhere
\end{align*}
\end{proof}

\section{Pure-Kernel Lean 4.36.0 Formalization and Audit}
\label{sec:lean}

Every definition, lemma, and theorem above has been formalized in pure Lean~4.36.0
(Mathlib4) in the standalone repository \url{https://github.com/ivan-fr/dual-smale-degree8-sos}.

\subsection{Reflection Engine and Micro-Sharded Architecture}

The core reflection engine (\texttt{DualSmaleLp/Degree8L2/Core.lean}, $1{,}489$ lines)
encodes canonical conjugation orbits of bidegree-$(6,6)$ power-sum monomials as sorted
index lists with collision-free base-$49$ keys stored in a statically balanced $565$-node
binary search tree (\texttt{N8MTree}, seeded in \texttt{Seed.lean}). Soundness lemmas
(\texttt{n8EvalTreeRe\_addGramRows}, \texttt{n8EvalTreeRe\_addPairCross\_of\_validBlock},
\texttt{n8EvalGramRe\_nonneg\_of\_cholDD}) prove inside Lean's logic that kernel
\texttt{rfl} verification of tree cancellation implies the exact real-part polynomial
identity over $\C^7$ and PSD nonnegativity of each Gram block.

To ensure fast, low-memory verification without ever invoking \texttt{native\_decide},
the certificate is decomposed into $71$ modular Lean files:
\begin{itemize}
  \item \textbf{Stage 1 ($14$ modules)}: \texttt{Defs}, \texttt{Core}, \texttt{Seed},
        and $11$ chunked data modules (\texttt{Block\{S51,S33e,S42\}Data},
        \texttt{Pair\{0..7\}Data}) with linear $O(n)$ degree-bound checks.
  \item \textbf{Stage 2 ($14$ parallel block shards)}: \texttt{BlockS60},
        \texttt{BlockS33o}, plus separate Cholesky--DD (\texttt{*DD}) and row-sliced
        Gram expansion shards (\texttt{*G0}--\texttt{*G3}) for \texttt{BlockS51},
        \texttt{BlockS33e}, and \texttt{BlockS42}.
  \item \textbf{Stage 3 ($32$ parallel pair shards)}: four outer-sliced micro-shards
        (\texttt{Pair\{0..7\}C0}--\texttt{C3}) per integer distinct-pair square, combined
        via $O(1)$ symbolic slice concatenation (\texttt{n8List\_drop\_take\_append}).
  \item \textbf{Stage 4 (assembly \& audit)}: the $11$ lightweight assemblers,
        \texttt{Identity.lean} (proving \texttt{H8\_exact\_sos} in $18\,\mathrm{s}$),
        \texttt{Degree8L2Global.lean} ($4.7\,\mathrm{s}$), \texttt{DualSmaleLp.lean},
        a forbidden-token check, and the strict axiom audit \texttt{check\_axioms.lean}.
\end{itemize}

\subsection{Zero-Trust Axiom Audit}

Running \texttt{lake env lean check\_axioms.lean} on GitHub Actions CI confirms zero
occurrences of \texttt{sorry}, \texttt{admit}, \texttt{native\_decide}, or custom
axioms, and produces the exact foundation report:
{\tiny
\begin{verbatim}
'DualSmaleLp.Deg8.H8_exact_sos'                    depends on axioms: [propext, Classical.choice, Quot.sound]
'DualSmaleLp.degree8_weighted_L2_global_poly'      depends on axioms: [propext, Classical.choice, Quot.sound]
'DualSmaleLp.degree8_weighted_L2_global'           depends on axioms: [propext, Classical.choice, Quot.sound]
'DualSmaleLp.degree8_dual_smale_global'            depends on axioms: [propext, Classical.choice, Quot.sound]
'DualSmaleLp.degree8_dual_smale_global_polynomial' depends on axioms: [propext, Classical.choice, Quot.sound]
'DualSmaleLp.degree9_weighted_L2_counterexample'   depends on axioms: [propext, Classical.choice, Quot.sound]
\end{verbatim}
}

\section{Concluding Remarks}
\label{sec:conclusion}

Corollary~\ref{cor:dichotomy} completely resolves the degree threshold for the
Kayumov--Khammatova weighted $L^2$ Tischler--Tyson inequality: $F_n(P) \ge 0$ holds
universally on $\mathcal{P}_n$ for $2 \le n \le 8$ and fails for $n \ge 9$.
Methodologically, our proof demonstrates that injecting a small number of explicit
integer distinct-pair squares ($K = 1$ at $n = 7$; $K = 8$ at $n = 8$) into the
syzygy-free multisymmetric power-sum ring suffices to bridge the gap between continuous
measure positivity and uniform-atom polynomial positivity at high degree, producing
pure algebraic SOS proofs verifiable entirely by kernel reduction in Lean~4.

A natural next challenge is to determine whether analogous distinct-pair SOS lifts
establish the \emph{unweighted} $L^4$ Dual Smale inequality $\Phi_{n,4}(P) \ge 1$ (or
the unweighted $L^2$ inequality $\Phi_{n,2}(P) \ge 1$) for degrees $n \ge 7$, where
no $F_n$-type failure occurs for $n \ge 9$~\cite{Besevic2026Lp}.



\begin{thebibliography}{15}

\bibitem{Besevic2026n8v2}
I.~Besevic,
\emph{The Dual Smale Mean Value Conjecture for Degree Eight: A Complete Pure
Lean 4 Kernel Proof via Two-Variable Grace--Walsh--Szeg\H{o} Collapse},
Preprint, 2026.

\bibitem{Besevic2026n9v2}
I.~Besevic,
\emph{The Dual Smale Mean Value Conjecture for Degree Nine: A Complete Pure
Lean 4 Kernel Proof via Hybrid Two-Variable Grace--Walsh--Szeg\H{o} Collapse},
Zenodo, DOI: 10.5281/zenodo.24646133, 2026.

\bibitem{Besevic2026n10v2}
I.~Besevic,
\emph{The Dual Smale Mean Value Conjecture for Degree Ten: A Complete Pure
Lean 4 Kernel Proof via Adaptive Two- and Three-Variable Grace--Walsh--Szeg\H{o}
Collapse},
Preprint, 2026.

\bibitem{Besevic2026Lp}
I.~Besevic,
\emph{The $L^p$ and Weighted-$L^p$ Dual Smale Mean Value Hierarchy: Exact All-Degree
Phase Transitions, Threshold Separation, and Pure Algebraic Sum-of-Squares Proofs
through Degree Seven},
Preprint, 2026, \url{https://github.com/ivan-fr/dual-smale-lp-sos}.

\bibitem{Dubinin2019}
V.~N.~Dubinin,
\emph{On the dual mean-value conjecture for complex polynomials},
Math.\ Notes \textbf{106} (2019), no.~1, 133--135.

\bibitem{DubininSugawa2009}
V.~N.~Dubinin and T.~Sugawa,
\emph{Dual mean value problem for complex polynomials},
Proc.\ Japan Acad.\ Ser.\ A Math.\ Sci.\ \textbf{85} (2009), no.~9, 135--137.

\bibitem{HKK2019}
A.~Hinkkanen, I.~R.~Kayumov, and D.~M.~Khammatova,
\emph{Dual Smale's mean value conjecture},
Proc.\ Amer.\ Math.\ Soc.\ \textbf{147} (2019), no.~12, 5227--5237.

\bibitem{HKK2025}
A.~Hinkkanen, I.~R.~Kayumov, and D.~M.~Khammatova,
\emph{Dual Smale's mean value conjecture for $n = 7$},
Constr.\ Approx.\ \textbf{61} (2025), 603--613, arXiv:2303.17586.

\bibitem{KK2026JMAA}
I.~R.~Kayumov and D.~M.~Khammatova,
\emph{On an inequality related to Dual Smale's mean value conjecture},
J.\ Math.\ Anal.\ Appl.\ \textbf{556} (2026), no.~1, Part~2, 130108,
DOI: 10.1016/j.jmaa.2025.130108.

\bibitem{KK2026PAMS}
I.~R.~Kayumov and D.~M.~Khammatova,
\emph{On a Tischler--Tyson type inequality for critical points of a complex polynomial},
Proc.\ Amer.\ Math.\ Soc.\ (2026), in press,
DOI: 10.1090/proc/17978.

\bibitem{Ng2007}
T.~W.~Ng,
\emph{Smale's mean-value conjecture and the amoeba},
Preprint, 2007.

\bibitem{Smale1981}
S.~Smale,
\emph{The fundamental theorem of algebra and complexity theory},
Bull.\ Amer.\ Math.\ Soc.\ (N.S.) \textbf{4} (1981), no.~1, 1--36.

\bibitem{Tischler1989}
D.~Tischler,
\emph{Critical points and values of complex polynomials},
J.\ Complexity \textbf{5} (1989), no.~4, 438--456.

\bibitem{Tyson2005}
J.~T.~Tyson,
\emph{Counterexamples to Tischler's strong form of Smale's mean value conjecture},
Bull.\ London Math.\ Soc.\ \textbf{37} (2005), no.~1, 95--106.

\end{thebibliography}
\end{document}